\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\kiwititle{Graphical partitions and dominance}{Leading constants for graphical partitions and dominance probabilities}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
Write $p(n)$ for the probability that a uniform partition of an even integer $n$ is graphical and $r(n)$ for the probability that two independent uniform partitions of $n$ are comparable in dominance order. We prove $p(n)\sim C_g n^{-\theta/2}$ and $r(n)\sim C_d n^{-\theta}$ with positive constants. Here $1/(4\sqrt3)\le\theta\le1/4$ is the persistence exponent of the stationary Gaussian process with covariance $(1+|t|/2)e^{-|t|/2}$. The powers come from one or two independent comparisons in the interior of a logarithmic interval. The constants record what happens at its ends and when the sizes are fixed exactly.
\end{abstract}
\maketitle

\section{Introduction}

A partition $\lambda$ of $n$ is a nonincreasing sequence of positive integers summing to $n$. We append zeros when necessary. In its Young diagram the row lengths are $\lambda_i$ and the column lengths form the conjugate partition $\lambda'$. Write $\lambda\unrhd\mu$ if $\sum_{i\le k}\lambda_i\ge\sum_{i\le k}\mu_i$ for every $k$. We call $\lambda$ graphical if it is the degree sequence of a simple graph.

What is the chance that a uniform partition is graphical? How does it compare with the chance that two independent uniform partitions are comparable under $\unrhd$? Denote these probabilities by $p(n)$ and $r(n)$, respectively. We will see that the second is asymptotically a constant times the square of the first along even integers.

Let $G$ be the continuous centered stationary Gaussian process of covariance $R$. Define $R$ and the persistence exponent $\theta$ by

\[
 R(t)=(1+|t|/2)e^{-|t|/2},\qquad
 \theta=\inf_{T>0}\frac{-\log\Pr(\min_{0\le t\le T}G(t)\ge0)}{T}.
\]

\begin{theorem}
\label{th:main}
We have $0<\theta<\infty$ and there are constants $C_g,C_d>0$ such that
\[
  p(n)\sim C_g n^{-\theta/2}\quad(n\text{ even}),\qquad
  r(n)\sim C_d n^{-\theta}.
\]
The probability that a uniform partition is dominated by its conjugate
is asymptotic to $C_g n^{-\theta/2}$ along all integers.
\end{theorem}

Thus $r(2n)/p(2n)^2\to C_d/C_g^2$. Among partitions of even size
dominated by their conjugates, the proportion that are graphical
tends to one. The constants are implicit.

\begin{corollary}\label{cor:rates}
The exponent satisfies $1/(4\sqrt3)\le\theta\le1/4$. In particular the power of $n$ in the denominator of the graphical probability lies between $1/(8\sqrt3)>0.0721$ and $1/8$.
\end{corollary}
We prove the bounds in Proposition~\ref{gaussian}. For graphicality they narrow the range $[0.003297210314,1/2]$ supplied by the earlier estimates below to $[1/(8\sqrt3),1/8]$.

\subsection{Earlier estimates}
Macdonald~\cite[Ch.~I, \S1, Ex.~18]{Mac} and Wilf (see Erdős and Richmond~\cite{ER}) asked about the vanishing of the comparability and graphical probabilities, respectively. Pittel~\cite{P99} proved both conjectures. Erdős and Richmond obtained a lower bound of order $n^{-1/2}$ for graphicality. Pittel later bounded both probabilities above by $\exp(-0.11\log n/\log\log n)$ and recorded the actual rates as open~\cite[p.~3 of the preprint]{ref1}.

Melczer, Michelen and Mukherjee~\cite{ref2} compared exponential walks with a Brownian functional and obtained polynomial upper bounds, including $O(n^{-0.003297210314})$ for graphicality. Theorem~\ref{th:main} proves that the exponents in their Problems 15 and 16
exist and equal $\theta/2$ and $\theta$, and gives asymptotic equivalents.
We do not know a closed form for $\theta$.\footnote{We follow the definition of $r(n)$ in the text of Problem 16. Its display reads $p(n)$.}
For the gap between earlier dominance bounds see Pak and Robichaux~\cite[\S9.2]{ref3}. Balister et al.~\cite{ref4} fix the number of vertices and vary the degree sum. They list the fixed-sum asymptotic as open.

The notes I pushed to the main branch of my repository on
12 December 2026~\cite{First} prove both equivalents, the limiting
ratio and the bounds of Corollary~\ref{cor:rates}.

\subsection{Why two powers occur}
The Durfee square is the largest square in the diagram, of side $d=\max\{i:\lambda_i\ge i\}$. Give the partition weight proportional to $\exp(-|\lambda|/M)$, with $M$ of order $\sqrt n$. Conditional on $d$, the columns to the right of the square and the rows below it are described by independent geometric variables. Conditional instead on total size $n$, we recover the uniform law.

For graphicality we compare the first $k$ columns with the first $k$ rows. A column of height $i$ to the right adds $\min(k,i)$ to the latter sum. An extra row of length $i$ below adds the same weight to the former. Their difference therefore involves a single pair of independent arrays. For $\lambda\unrhd\mu$ we compare the rows of $\lambda$ with those of $\mu$ and, in reverse order, the columns of $\mu$ with those of $\lambda$. These comparisons use disjoint pairs of arrays.

At intermediate indices $k$, dividing the differences by $2M\sqrt k$ gives a process close to $G(\log k)$. The time available is $T=\log M+O(1)$. One comparison staying positive costs roughly $e^{-\theta T}$, hence $n^{-\theta/2}$, and two cost its square. Part I makes this argument precise at the level of powers.

For equivalents, errors at bounded $k$ and at $k$ of order $M$ matter. Part II conditions on Gaussian survival with a small allowance at each end. In the middle, a failed comparison has vanishing conditional probability as we move away from the ends. At each end the tests converge, but to different objects, exponential sums at the left and Gaussian paths at the right. A reserved block of large indices enforces the exact size. Its lattice probability has the same order $M^{-3/2}$ as the unconditional size probability, so only a constant remains after division. Part III proves the Gaussian result that separates the two ends and supplies an equivalent for survival itself.

The main notation is as follows.

\smallskip
\noindent\begin{tabular}{@{}ll@{}}
$M,\ S=M^{3/2}$ & size parameter and scale of size fluctuations\\
$b=\log 2,\ c=b/2$ & limiting side ratio and start of the final block\\
$m_0,\ K,\ J_0$ & low-array cutoff and comparison window in Part I\\
$m=\lfloor cM\rfloor,\ T=\log(m+1)$ & cutoff and time horizon in Part II\\
$a$ & number of comparisons, one or two\\
$D,\ J$ & barrier allowance and distance from an endpoint\\
$Z,\ \nu_D$ & reference probability and measure with sizes imposed
\end{tabular}

\Needspace{10\baselineskip}
\section*{Part I. The logarithmic rates}
\setcounter{section}{0}
\renewcommand{\theHsection}{I.\arabic{section}}
\renewcommand{\thesection}{I.\arabic{section}}

\section{The Gaussian exponent}

\begin{proposition}\label{gaussian}
The infimum defining $\theta$ is the limiting exponential rate. Replacing zero by any constant barrier depending on $T$ and tending to zero leaves the rate unchanged. The bounds of Corollary~\ref{cor:rates} hold.
\end{proposition}
\begin{proof}
With standard Brownian motion $W$ on the positive half line put
\[
 G(\log k)=(2k)^{-1/2}\int_0^\infty \min(1,k/x)\,dW(x),\qquad k>0.
\]
Integration of the product of two kernels gives $R$. This process has a continuously differentiable version, since the unnormalized integral is $W(k)+k\int_k^\infty x^{-1}dW(x)$ with derivative $\int_k^\infty x^{-1}dW(x)$. Nonnegative covariances and Gaussian association~\cite{Pitt} give supermultiplicativity of the survival probabilities (apply first on finite grids). These probabilities are positive on bounded intervals, for example by regressing on the starting value and using the continuous independent residual. Thus the infimum is a limit as $T\to\infty$. To see positivity, sample at a fixed spacing so large that all covariance matrices have eigenvalues in $[.9,1.1]$ by row sums. On $m$ samples, bounding the Gaussian density by $(1.1/.9)^{m/2}$ times that of independent variables of variance $1.1$ gives an exponentially small orthant probability.

The same exponent holds for any constant barrier $o(1)$ as $T\to\infty$. In fact shifting the white noise by $C\delta x^{-1/2}\mathbf1_{[1,e^T]}(x)$ raises the process by at least $\delta$ on $[0,T]$ for $T\ge2$ and a fixed large $C$, by integrating over $[k/e,k]$ or $[k,ek]$ inside the support. The squared shift norm is $C^2\delta^2T$. By Cameron–Martin and Hölder with exponent $q>1$, a shifted probability of an event of original probability $a$ is at most $a^{1-1/q}\exp((q-1)C^2\delta^2T/2)$. Apply this to pass from the $+\delta$ barrier to zero, and from zero to $-\delta$, then take $q\to\infty$ slowly as $\delta\to0$.

Useful explicit bounds are
\[
 \frac1{4\sqrt3}\le\theta\le\frac14.
\]
Indeed the normalized Lamperti transform of integrated Brownian motion has covariance $I(t)=(3e^{-|t|/2}-e^{-3|t|/2})/2$ by direct integration and persistence exponent $1/4$ (see Aurzada and Kilian~\cite[\S\S1--2]{ref6}). Using strict or weak inequalities here has the same effect, since regression on the starting value gives a continuous distribution of the minimum on compact intervals by the strictly positive covariance. With $x=|t|/2$ and $a=1/\sqrt3$, we have $I(t)\le R(t)\le I(at)$. The first inequality uses $1-e^{-2x}\le2x$. For the second, $3e^{(1-a)x}-e^{(1-3a)x}$ has value and derivative two at zero and nonnegative second derivative on the positive half line because $3(1-a)^2=(1-3a)^2$. Slepian's inequality~\cite{Slepian} gives the bounds.
\end{proof}

\section{Durfee coordinates and the final block}

Use $n$ for the target size (even in the graphical problem). Set $b=\log 2$, and choose $M$ by
\[
 n=M^2\left(b^2+2\int_0^b\frac{x}{e^x-1}\,dx\right).
\]
The bracket equals $\pi^2/6$, so $M=\sqrt{6n}/\pi$.
Draw partitions with probability proportional to $e^{-|\lambda|/M}$. Conditional on size $n$ these are uniform. A Durfee square of side $d$ leaves independent diagrams on the right and below. For $1\le i\le d$, let $X_i$ count right-hand columns of height $i$ and $Y_i$ lower rows of length $i$. Given $d$ they are independent geometric variables with
\[
 \Pr(X_i\ge a)=\Pr(Y_i\ge a)=e^{-ia/M}\qquad(a\ge0\text{ integral}).
\]
Consequently the size equals $d^2+\sum_{i\le d}i(X_i+Y_i)$. For $k\le d$ the first $k$ rows and first $k$ columns have sums respectively
\[
 kd+\sum_{i\le d}\min(k,i)X_i,\qquad kd+\sum_{i\le d}\min(k,i)Y_i.
\]
The side probabilities are proportional to $e^{-d^2/M}\prod_{i\le d}(1-e^{-i/M})^{-2}$. The ratio of successive weights is $e^{1/M}(e^{(d+1)/M}-1)^{-2}$. Its logarithm has derivative at most $-2/M$ and derivative $O(1/M)$ near $bM$, with zero at $bM+O(1)$. Thus $|d-bM|\le\sqrt M$ has probability bounded below and $|d-bM|>\sqrt M\log M$ has probability smaller than every inverse power of $M$. We call $|d-bM|\le\sqrt M$ the narrower window and $|d-bM|\le\sqrt M\log M$ the wider window. In the narrower window the conditional expected size is $n+O(M^{3/2})$ by Riemann summation.

Fix $c=b/2$.
\begin{lemma}[Final block]\label{bridge}
Consider one array $X$ on $cM<i\le d$, $d/M\to b$. The probability that $\sum iX_i$ equals a specified integer is $O(M^{-3/2})$. If the centered target divided by $M^{3/2}$ is $z$ in a fixed compact set, the same probability is $\gg M^{-3/2}$ even with the additional requirement that the path of centered partial sums, divided by $M^{3/2}$ and linearly interpolated in relative index time, lies within any fixed positive uniform distance of the line $t\mapsto zt$ on $[0,1]$.
\end{lemma}

\begin{proof} The unconditioned paths converge by the functional CLT for independent triangular arrays to a Brownian motion with deterministic time change given by the integrated variance density $x^2e^x/(e^x-1)^2$ from $c$ to $c+(b-c)t$. The summands after division by $M$ have uniformly bounded moments of each fixed order. On any fixed positive-length subinterval of indices the same CLT has a uniform lattice local version for the sum, with lattice spacing $M^{-3/2}$ after rescaling. Indeed at frequency $|w|\le\pi$ the unscaled characteristic function is bounded by
\[
 \exp\left(-c_1\sum_i\sin^2(iw/2)\right)
 \le \exp(-c_2 M\min(1,M^2w^2)).
\]
The second bound follows for small $M|w|$ by the small-angle estimate, for bounded $M|w|$ away from zero by Riemann sums, and for large $M|w|$ by the geometric series. Fourier inversion and the CLT give the assertion. Conditional on the exact endpoint along a subsequence $z\to z_0$, the local estimates on the remaining segment give the finite-dimensional distributions of the Gaussian bridge to $z_0$ by weighting the unconditioned path by the last-segment probability divided by the full probability. Tightness on each half follows by the same bounded ratio, reversing the increments on the second half. The time-changed bridge has full support on continuous paths with those endpoints by Brownian bridge support and invertibility of the time change. This proves the estimate uniformly by subsequences.
\end{proof}

\begin{corollary}\label{size} The unconditioned probability of size exactly $n$ is $\asymp M^{-3/2}$. \end{corollary}
\begin{proof} For the upper bound reserve one final block in the wider side window. For the lower bound take the narrower window, use Chebyshev on the other summands (total variance $O(M^3)$), and apply the bridge estimate at the residual target.
\end{proof}

\section{A pair of low arrays}

For two independent arrays of the geometric variables put
\[
 H_k=\sum_{i=1}^{m_0}\min(k,i)(X_i-X'_i).
\]
Here we choose
\[
 m_0=\lfloor M/(\log M)^8\rfloor,\quad
 K=\lceil(\log M)^8\rceil,\quad J_0=\lfloor m_0/(\log M)^8\rfloor .
\]
\begin{lemma}[Interior comparison]\label{low}
For any deterministic $\delta_M=o(1)$,
\begin{equation}\label{e:I1}
 \Pr(H_k\ge \delta_M M\sqrt k\text{ for }K\le k\le J_0)=M^{-\theta+o(1)}.
\end{equation}
\end{lemma}
\begin{proof}
Write $X_i=\lfloor ME_i/i\rfloor$ with independent mean-one exponentials, and likewise for $X'_i$. The centered differences of the rounding errors contribute at most $O(k\sqrt{m_0}\log M)$ simultaneously by Hoeffding, outside events of probability smaller than any inverse power. The Komlós--Major--Tusnády coupling~\cite{KMT} (see also~\cite[Lemma 13]{ref2}) for the iid differences $E_i-E'_i$ of variance two matches their partial sums to $\sqrt2 W(i)$ with uniform error $O(\log^2 M)$ and the same exceptional probability. The resulting weighted error is $O(M\log^2 M)$ by summation by parts since $\min(k,i)/i$ decreases. Replacing the Brownian increment weights by $\min(1,k/x)$ on each unit interval costs a Gaussian error with standard deviation $O(M)$ since the squared oscillations sum to at most one. Extending the integral beyond $m_0$ costs standard deviation $O(Mk/\sqrt{m_0})$. A union bound introduces a factor $\log M$ for simultaneous estimates. For clarity, the respective errors from rounding, strong approximation, replacing the weights and extending the integral, in units of $M\sqrt k$, are bounded up to constant factors by
\[
 \frac{\sqrt{k m_0}}{M}\log M,\qquad
 \frac{\log^2 M}{\sqrt k},\qquad
 \frac{\log M}{\sqrt k},\qquad
 \sqrt{k/m_0}\log M .
\]
The lower cutoff $K$ controls the middle two terms, and the upper cutoff $J_0$ controls the other two. Thus
\[
 H_k/(2M\sqrt k)=G(\log k)+o(1)
\]
uniformly on the indicated range outside a superpolynomially small failure event. The continuous-time gaps between the samples cost $o(1)$ as well, since the stationary continuous Gaussian derivative has supremum $O(\log M)$ there with the same tail bound by the Gaussian supremum inequality on unit intervals. Now $\log(J_0/K)\sim\log M$, proving \eqref{e:I1}.
\end{proof}

\begin{lemma}[Extension to the end blocks]\label{lowall}
For the entire low array,
\begin{equation}\label{e:I2}
 \Pr(H_k\ge0\text{ for all }1\le k\le m_0)\ge M^{-\theta+o(1)} .
\end{equation}
\end{lemma}
\begin{proof}
The omitted ranges are covered by $O(\log\log M)$ dyadic intervals $a\le k\le\min(2a,m_0)$. Each block event has probability bounded below uniformly. Indeed the indices $a/2<i\le a$ give a common random offset with standard deviation comparable to $M\sqrt a$. The probability of exceeding any fixed multiple of this scale is bounded below by the CLT if $a\to\infty$, and by the exponential limit if $a$ stays bounded. The rest has expected supremum of absolute value $O(M\sqrt a)$ independently. For this last bound use the variance for the terms up to $a/2$, and for indices above $a$ use the maximal inequality on reversed partial sums of $X_i-X'_i$, with variance sum $O(M^2/a)$, multiplying by at most $2a$ by summation by parts. All events are increasing in the independent differences, so Harris's inequality~\cite{Harris} and \eqref{e:I1} prove \eqref{e:I2}.
\end{proof}

In \eqref{e:I2} we may additionally require that each array's centered total $\sum_{i\le m_0}i(X_i-\mathbf E X_i)$ be at most $M\sqrt{m_0}\log M$ in absolute value. The failure probability is superpolynomially small by Bernstein's inequality for uniformly exponential tails of $iX_i/M$.

\section{Joining the scales}

\begin{lemma}[Diagram tests]\label{tests}
For even $n$, graphicality is equivalent to
\[
 \sum_{i\le k}(\lambda'_i-\lambda_i)\ge k \qquad(1\le k\le d).
\]
For partitions of the same size, $\lambda\unrhd\mu$ is equivalent to the row tests for $\lambda\unrhd\mu$ and the column tests for $\mu'\unrhd\lambda'$ through the larger Durfee side $d_{\max}$.
\end{lemma}
\begin{proof}
The first criterion is the Durfee form of the Erdős--Gallai theorem~\cite{EG}. For this formulation see~\cite[Lemma 1]{ref2}. Conjugation reverses dominance. Indeed $\sum_{i\le t}\lambda'_i=n-\max_{j\ge0}(\sum_{i\le j}\lambda_i-jt)$, which gives necessity. For $k>d_{\max}$ we have
\[
 \sum_{i\le k}\lambda_i=\min_{0\le t\le d_{\max}}
 \left(kt+n-\sum_{i\le t}\lambda'_i\right)
\]
since $t=\lambda_k$ is a minimizer. The same holds for $\mu$, proving sufficiency.
\end{proof}

\begin{proposition}[Logarithmic rates]\label{powers}
We have $p(n)=n^{-\theta/2+o(1)}$ for even $n$ and $r(n)=n^{-\theta+o(1)}$ for all $n$.
\end{proposition}
\begin{proof}
Use one partition and one ordered pair of arrays $(Y,X)$ for graphicality, or two partitions $\lambda,\mu$ and two ordered pairs $(X^\lambda,X^\mu)$ and $(Y^\mu,Y^\lambda)$ for the direction $\lambda\unrhd\mu$. Write $a=1,2$ respectively for the number of partitions, also the number of independent ordered pairs. An array in first position has sign $+$, the other sign $-$. For each pair we seek nonnegative differences of the corresponding cumulative sums, with a further margin $k$ required in the graphical case by Lemma~\ref{tests}.

\emph{Upper bound.} Work in the wider side window for all partitions. For $K\le k\le J_0$ all indices above $m_0$ have weight $k$. The centered contribution from these indices in an array has absolute value at most $O(kM\log M/\sqrt{m_0})$ except with superpolynomially small probability. This follows by Bernstein since the variance sum before multiplication by $k$ is $O(M^2/m_0)$ and the exponential scale is $O(M/m_0)$. Between two sides in the window the unequal expected contributions, including square terms, differ by $O(k\sqrt M\log M)$ since unmatched indices are near $bM$. Both errors are $o(M\sqrt k)$. Each comparison therefore requires the event in \eqref{e:I1} with a vanishing negative barrier, up to negligible exceptions. These events involve only low indices. Given those indices, achieving all $a$ exact sizes costs at most $O(M^{-3a/2})$ by the final-block estimate. Dividing by the unconditioned size probabilities gives $M^{-a\theta+o(1)}$ as an upper bound.

\emph{Middle blocks for a lower bound.} We restrict all sides to the narrower window and impose \eqref{e:I2} and the additional size bounds in every pair. For $k>m_0$ the low contributions to comparisons remain nonnegative, being constant. Partition the indices $m_0<i\le cM$ into $O(\log\log M)$ blocks $(l,u]$ with $2l\le u\le4l$, by doubling and merging the last short block. On each, with probability bounded below independently of the block, require the following two properties for each pair.

\begin{itemize}
\item the contribution to its comparison is nonnegative simultaneously for all $k$,
\item each individual centered weighted total on the block is at most $3M\sqrt l$ in absolute value.
\end{itemize}

Indeed the paths of centered weighted sums $\sum_{l<i\le v}i(X_i-\mathbf E X_i)/(M\sqrt l)$ in relative index time can be required to lie within $1/10$ of the lines $t$ and $-t$ respectively. This has uniformly positive probability by the functional CLT along every subsequence on which $l/M$ and $u/l$ converge. The variance density after scaling is bounded above and below by positive constants, using the continuous extension of $x^2e^x/(e^x-1)^2$ to zero. For comparison, multiply the increments by $w_i=\min(k/i,1)$, a decreasing sequence with $\max w_i\le4\min w_i$. The two lines give at least $2\min w_i$ in normalized units and the error by summation by parts is at most $.2\max w_i$. The expectations cancel. This proves both properties. The product cost over blocks is $M^{-o(1)}$ and the total size error per array through the middle blocks is $O(M^{3/2})$ by geometric summation.

\emph{Exact sizes and the final comparisons.} Put $S=M^{3/2}$. For each partition the two remaining centered totals on $cM<i\le d$ must add to a prescribed value bounded by $C S$ in absolute value, for a fixed $C$, by the preceding bounds and the narrower side window. Prescribe the positive array's centered total in $[A S,(A+1)S]$ for a fixed sufficiently large $A>C+1$, and the negative array's total by the exact size. There are $\asymp S$ choices of the first lattice value, each giving an admissible lattice value for the second since the target size is integral. Require each normalized path to lie within uniform distance $1$ of the straight line through its endpoints. By the bridge estimate and independence this costs probability $\gg S^{-1}$ per partition, uniformly in the earlier choices.

For $1\le k\le d_{\min}$, the least side, the final centered contribution of a positive array is at least
\[
 S\left(A\min_{cM<i\le d}w_i-\max_{cM<i\le d}w_i\right),
\]
by summation by parts, and the negative array has at least the same favorable contribution with $A$ replaced by $A-C$. Here $\min w_i\ge k/(2M)$ and $\max w_i\le k/(cM)$. The deterministic differences from unequal sides, including the squares, cost $O(k\sqrt M)$ as before in the narrower window. Thus the margins can be made at least $B_* k\sqrt M$ for any fixed $B_*$ by choosing $A$ sufficiently large. This proves graphicality when $n$ is even.

For dominance both directions of comparison (rows and reversed columns) continue to hold through the larger side $d_{\max}$ if $B_*$ is large. Indeed there are at most $2\sqrt M$ additional indices, and every additional row or column has length $O(M)$ with an absolute constant independent of $A$ for sufficiently large $M$. For the smaller side these lengths are at most its side. For the larger side use the row and column lengths at index $d_{\min}$, which equal $d_{\max}$ plus sums of at most $2\sqrt M+1$ unweighted terminal variables. Their means sum to $O(\sqrt M)$ and their centered sums are $O_A(\sqrt M)$ by the path bounds and summation by parts with $1/i$. Thus the total possible loss is bounded by an absolute multiple of $M^{3/2}$.

Lemma~\ref{tests} now gives the comparisons for all $k$.

Multiplying the probabilities and dividing by the probability of the $a$ size constraints gives a lower bound $M^{-a\theta+o(1)}$. Either direction for comparability costs at most a factor two. Since $M\asymp\sqrt n$, the asserted exponents follow.
\end{proof}

\Needspace{10\baselineskip}
\section*{Part II. The leading constants}
\setcounter{section}{0}
\renewcommand{\theHsection}{II.\arabic{section}}
\renewcommand{\thesection}{II.\arabic{section}}

\section{Sizes and comparisons}\label{sizes}

We return to the Boltzmann law of Section~I.2. The cutoff is now a fixed fraction of the size parameter, in place of the smaller $m_0$ of Part I. Thus $b=\log 2$, $n=M^2(b^2+2\int_0^b x/(e^x-1)\,dx)$, $c=b/2$, $m=\lfloor cM\rfloor$, $S=M^{3/2}$. The Durfee side $d$ satisfies $u=(d-bM)/\sqrt M\Rightarrow N(0,1/4)$. Indeed the log weight ratio is $-4(d-bM)/M+O((d-bM)^2/M^2+1/M)$ near $bM$. Summing gives relative weight $e^{-2u^2+o(1)}$ on compacts and the derivative bound gives a uniform Gaussian tail. Restrict to $|u|\le\log M$, with superpolynomially small loss. Outside the window the reference noises below can be sampled independently of the arrays.

Given the side take the independent geometric arrays $X,Y$ of Section~I.2. Write
\[
 V_i^X=i(X_i-\mathbf E X_i)/M,\qquad
 \sigma(x)=x/(2\sinh(x/2)),\quad \sigma(0)=1.
\]
Expectations are given the side. The $V_i$ have variance $\sigma(i/M)^2$ and uniformly bounded exponential moments near zero. The exact size condition is
\begin{equation}\label{e:II2}
 M^{-1/2}\sum_{i\le d}(V_i^X+V_i^Y)=z_M(d)
 =\frac{n-d^2-2\sum_{i\le d}i/(e^{i/M}-1)}S=-4bu+o(1),
\end{equation}
uniformly in this window by Riemann summation.

Take $a=1$ for graphicality, $a=2$ for the ordered comparison $\lambda\unrhd\mu$. Form the $a$ ordered array pairs $(Y,X)$ or $(X^\lambda,X^\mu),(Y^\mu,Y^\lambda)$ respectively. For $1\le k\le d_{\min}$ test the difference of the corresponding cumulative sums, first minus second, subtracting also $k$ for graphicality. Require each result to be nonnegative. For domination by the conjugate omit the subtraction. In the two-partition case continue the row and reversed column tests through $d_{\max}$ using actual rows and columns. These are necessary and sufficient by Lemma~\ref{tests}, including the conjugate case by taking the dominant partition equal to the conjugate. For an array from side $d$, the cumulative sum at $k\le d$ is
\[
 kd+\sum_{i\le d}\min(k,i)/(e^{i/M}-1)
       +M\sum_{i\le d} w_k(i)V_i,\qquad w_k(x)=\min(1,k/x).
\]
Call the event of all comparisons $B$. Each test for $k\le m$ is normalized by dividing by $2M\sqrt k$.
\subsection*{A Gaussian endpoint theorem}
The following fact about positive moving averages is useful here because the comparison takes place on a finite interval. General results on persistence exponents concern the exponential rate~\cite{AS,FFM}.
For integrated random walks, Denisov and Wachtel~\cite[Theorem~1 of the preprint]{DW}
obtain a leading constant by discrete potential theory. Here we also need the multiplicative constant for truncated noise and the joint conditional law at the endpoints. We prove the endpoint statement here. We have found no version in the cited works that gives both conclusions for these truncated kernels.
Let $g$ be strictly positive and locally absolutely continuous on the line, with $|g(x)|+|g'(x)|\le C e^{-\omega |x|}$ almost everywhere for some $\omega>0$. For white noise $W$ on $[0,T]$ set
\[
 X_T(t)=\int_0^T g(s-t)\,dW(s),\qquad 0\le t\le T .
\]
For $T\ge2$, fixed $D\ge0$ and $0<\eta<\omega$, condition on
\[
 A_T(D)=\{ X_T(t)\ge -D e^{-\eta\min(t,T-t)}\text{ throughout}\}.
\]
Write $Z_T=\Pr(A_T(0))$. The following theorem is proved in Part III.

\begin{theorem}[Gaussian endpoints]\label{ends}
\begin{enumerate}
\item Under this conditioning, the noises seen from the two ends converge locally and jointly to \emph{independent} half-line laws.
\item $\Pr(A_T(D))/Z_T$ tends to a finite positive limit.
\item For the stationary convolution $X$ using all of $\mathbb R$, let $\theta_g$ be its exponential persistence rate at zero. Then

\[
          Z_T\sim C^{\rm cut}(g) e^{-\theta_g T},\qquad
          \Pr(\min_{[0,T]}X\ge0)\sim C^{\rm stat}(g) e^{-\theta_g T}
\]
with strictly positive finite constants depending on the kernel.
\item On any specified unit interval, the conditional probability of a margin at most $\epsilon$ above the barrier is at most $C\epsilon$ for $0<\epsilon\le1$, uniformly in $T,D$.
\item For survival on the same set of times in $[0,T]$ above two nonpositive continuous barriers, the absolute change in log probability is at most $C$ times the sum over unit blocks of the supremum of the absolute barrier change on each block.
\item At either end, the limiting noise on a fixed finite prefix is absolutely continuous relative to ordinary white noise, even conditionally on the remaining noise beyond that prefix.
\end{enumerate}
\end{theorem}
The rate exists by Gaussian association and supermultiplicativity of the survival probabilities. It is finite by positive probability on unit intervals, and positive by sampling at sufficiently large fixed spacing. Indeed the sampled covariance after normalization has all eigenvalues in $[1-\epsilon,1+\epsilon]$ by summability at that spacing, giving orthant probability at most $(\sqrt{(1+\epsilon)/(1-\epsilon)}/2)^r$ for $r$ samples by density comparison.

Local convergence of white noises means weak convergence of their primitives uniformly on compact sets, with reversal at the right using the primitive $W([T-t,T])$. We can include any finite number of fixed compactly supported $L^2$ tests.

\section{A reference event and local conditioning}

For each array take independent white noise $W$ on $[1,m+1]$. Write $T=\log(m+1)$ and $d_T(t)=\min(t,T-t)$. For each pair use
\[
 U(\log k)=\frac1{2\sqrt k}\int_1^{m+1} w_k(x)\,(dW^+(x)-dW^-(x)),
               \qquad 1\le k\le m+1.
\]
In logarithmic coordinates $s=\log x$ the normalized difference noise has kernel $g(s-t)=2^{-1/2}e^{-|s-t|/2}$. Its full-line covariance is $R$. Fix $\eta>0$ sufficiently small as specified below. Let $A(D)$ require all outputs above $-D e^{-\eta d_T(t)}$ throughout, $D\ge0$, and $Z=\Pr(A(0))$.

\begin{lemma}[Reference probabilities]\label{reference}
For all $a$ independent comparisons together we have
\begin{equation}\label{e:II3}
 Z\sim C_{0,a} e^{-a\theta T},\qquad
 \Pr(A(D))/Z\longrightarrow C(D)\in[1,\infty)
\end{equation}
for fixed $D$. Under $A(D)$ the log-coordinate noises seen from both ends converge jointly on compact sets with independent ends, each locally absolutely continuous with respect to the ordinary noise law. Independent sum noises are unaffected. On each unit interval the conditional chance that any output comes within $\epsilon$ of its barrier is $O(\epsilon)$, uniformly in $D$. For every $D\ge0$, uniformly in the horizon,
\begin{equation}\label{e:II4}
                    \Pr(A(D))/Z\le C(1+D)^C .
\end{equation}
\end{lemma}
\begin{proof}
The kernel is locally absolutely continuous and $|g'|=g/2$ almost everywhere. It satisfies Theorem~\ref{ends} with decay rate $1/2$ and stationary exponent $\theta$. The $a$ difference noises are independent. The intersection conditions each one separately, so the probabilities multiply and the exponent becomes $a\theta$. Orthogonal sum noises retain their original law. Parts (4) and (6) of Theorem~\ref{ends} give the margin bound and local absolute continuity.
To see why the ratio grows at most polynomially in $D$, drop tests within $\eta^{-1}\log(1+D)$ of the ends. For barrier zero this costs at most the right hand side by association and the uniform unit probability bound. For the remaining tests the sum of barrier changes over unit blocks is bounded, so Theorem~\ref{ends}(5) bounds the remaining probability ratio by a constant.
\end{proof}

\begin{lemma}[Local conditioning]\label{local}
For an interval of log time of length at most two and any random variable $F$ measurable with respect to its noises and independent auxiliary randomness,
\begin{equation}\label{e:II5}
               \|F\|_{L^p(A(D))}\le C_p \|F\|_{2p},\qquad p\ge1.
\end{equation}
\end{lemma}
\begin{proof}
On a log interval $I$ of length at most two, the marginal law of all the noises there under $A(D)$ has density at most $C(1+H)^C$ relative to their original law, where $H$ is the sum of suprema of the absolute noise primitives started at the left of $I$. Indeed by integration by parts the contribution to each output is bounded by $C H e^{-\mathrm{dist}(t,I)/2}$. Given these noises, discard tests within $l=2\log(1+H)+2$ of $I$. An independent replacement has its own $H$ bounded by a fixed constant with probability at least $1/2$. Therefore the conditional probability of acceptance is at most twice the unconditional probability of the retained tests with barriers lowered by $C'(1+H)e^{-\mathrm{dist}(t,I)/2}$. As for \eqref{e:II4} this is at most $C e^{Cl}\Pr(A(D))$. The same reasoning works for any fixed length with constants depending on it. The density bound has bounded second moment by the Gaussian maximal inequality. Cauchy--Schwarz applied to $|F|^p$ gives \eqref{e:II5}.
\end{proof}
For fixed compact pieces we can include measurable functions of the left noise in the joint endpoint convergence. Approximate bounded functions by bounded continuous ones in ordinary $L^2$, using \eqref{e:II5} and the limiting absolute continuity. Independent auxiliary randomness may also be included.

\section{Coupling on a dyadic block}

\begin{lemma}[Block coupling]\label{couple}
For each array separately couple its $V_i$ through $m$ on independent blocks $L\le i<2L$ for dyadic $L$, stopping at $m$. Use only the corresponding noise on $[L,\min(2L,m+1)]$ and local auxiliary randomness. For every fixed $p\ge2$ arrange
\begin{equation}\label{e:II6}
 \left\|\max_j\left|\sum_{i=L}^j V_i-
           \int_L^{j+1}\sigma(x/M)\,dW(x)\right|\right\|_p
          \le C_p\sqrt L\, L^{-\rho},
\end{equation}
where $j$ runs over this block and we may use $\rho=1/32$.
\end{lemma}
\begin{proof}

For $L\le\sqrt M$ couple iid $E_i-1$ with $E_i$ standard exponentials to ordinary noise increments by a rule independent of $M$ for full blocks. Use $X_i=\lfloor ME_i/i\rfloor$. The cost of the centered rounding errors even summed absolutely is $O(L^2/M)$ and that of changing the noise integrand from $1$ to $\sigma(x/M)$ is $O_p(\sqrt L(L/M)^2)$ in maximal $L^p$ norm. For larger blocks couple $V_i$ directly to increments with integrand $\sigma(x/M)$.

In both couplings split into chunks of $q=\lfloor\sqrt L\rfloor$ indices with a possible shorter last chunk. Couple each standardized full chunk sum by increasing quantiles to the standardized Gaussian integral there, then sample the entries conditionally on the sum. This preserves the product law of the entries. The standardized sum has Kolmogorov distance $O(q^{-1/2})$ from normal by Berry–Esseen and uniformly bounded moments of each fixed order. The quantile coupling therefore has mean absolute error $O(q^{-3/8})$ by integrating the difference of distribution functions on $[-q^{1/8},q^{1/8}]$ and bounding the tails by fourth moments. Interpolation with $L^4$ gives $L^2$ error $O(q^{-1/8})$. The two standard deviations are comparable to $\sqrt q$ and have relative difference $O(1/M)$ or zero by smoothness of $\sigma$. Thus the independent centered unstandardized errors have second norms $O(\sqrt q\,q^{-1/8})$ and $p$-norms $O_p(\sqrt q)$.
By Rosenthal's inequality and the martingale maximal inequality the cumulative error over chunk endpoints has maximal norm
\[
          O_p(\sqrt L\,q^{-1/8}+(L/q)^{1/p}\sqrt q).
\]
The second term also bounds the maximum of within-chunk fluctuations by the same inequalities separately on each side and summing $p$th moments, including the final short chunk sampled independently. Taking $p\ge8$ proves \eqref{e:II6} and covers smaller moments. In this argument subscripts on $O$ denote dependence of the constant.
\end{proof}

Estimate \eqref{e:II6} holds also under $A(D)$ by \eqref{e:II5}, and between cell endpoints by the same within-chunk bound for continuous noise integrals. Changing $\sigma$ to one costs an additional $C_p\sqrt L(L/M)^2$. Thus replacing the weighted sum of $V_i$ through $m$, divided by $2\sqrt k$, by the corresponding reference integral costs on each block at most
\[
 C_p\min(1,k/L)\sqrt{L/k}\,(L^{-\rho}+(L/M)^2)
\]
in conditional norm by integration by parts with $w_k$ (place each atom at $i$, using also the within-cell bound). This holds for the supremum over comparable $k$ with a fixed factor. Summing over blocks gives $C_p(k^{-\rho}+\sqrt{k/M})$. We may take the reference at any $t$ with $k=\min(m,\lfloor e^t\rfloor)$, since varying its argument by at most two in the original coordinates costs $O_p(1/k)$ uniformly on a log unit interval. Indeed $U$ is differentiable and its derivative is a difference of two one-sided exponential convolutions with bounded maximal norms there by \eqref{e:II5}, integration by parts and geometric summation.

\section{Inserting the lattice constraints}

\begin{lemma}[Exact sizes and interior tests]\label{interior}
Let $\nu_D$ denote the conditional law given $A(D)$, restricted to the side window and the $a$ exact size events, and multiplied by $S^a$. Its mass is uniformly bounded. With $\eta=\rho/2$, for fixed $D$ the $\nu_D$-mass of a failed comparison with $J\le\log k\le T-J$ tends to zero uniformly as $J\to\infty$.
\end{lemma}
\begin{proof} Given the sides and initial arrays, the final arrays $m<i\le d$ are independent with the original laws before imposing sizes. Reserve one per partition and apply the uniform $O(1/S)$ bound of Lemma~\ref{bridge}. This bounds integrals of nonnegative functions of the initial arrays, noises, sides and any one final array per partition by a constant times their integrals before imposing sizes. In particular \eqref{e:II5}–\eqref{e:II6} still give the stated moment bounds. Each final array has, in every fixed moment, bounded supremum of its partial sums of $V_i/\sqrt M$ by the same maximal inequalities, reserving its partner. At $k\le m$ its normalized contribution is therefore $O_p(\sqrt{k/M})$ by summation by parts. The normalized deterministic differences in II.1 are bounded by $C(1+\sum |u|)\sqrt{k/M}$.

Consequently on any log unit interval at distance $l$ from the nearer endpoint, the supremum of the discrepancy between the reference outputs and the corresponding normalized tests at $\min(m,\lfloor e^t\rfloor)$ has $L^p(\nu_D)$ norm at most
\begin{equation}\label{e:II7}
                          C_p e^{-\rho l}.
\end{equation}
This includes both pairs in the dominance problem. Take $\eta=\rho/2$. For fixed $D$ the $\nu_D$-mass of failure of any test in $J\le\log k\le T-J$ tends to zero uniformly as $J\to\infty$. Sum the margin estimates of Lemma~\ref{reference} with tolerance $D e^{-\eta l}+e^{-\rho l/2}$ and use \eqref{e:II7} with Markov's inequality. The margin estimates pass to $\nu_D$ by the same reserved-array bound.
\end{proof}

\section{Joint endpoint limits}

We describe the limiting finite measure. Draw the side fluctuations $u$ independently with law $N(0,1/4)$, one per partition. Independently of these, take the two limiting families of noises of Lemma~\ref{reference} and the independent auxiliary variables of Lemma~\ref{couple}. The signs $+,-$ always refer to the ordered pairs of arrays in Section~\ref{sizes}.

At the left end use the exponential coupling of Lemma~\ref{couple} on every fixed dyadic block of each array. The limiting tests for each pair are
\[
  L_k=\frac{1}{2\sqrt k}\sum_{i\ge1} w_k(i)(E_i^+-E_i^-),\qquad k\ge1.
\]
At the right end, let $W_R$ be the corresponding log-coordinate noise for each array, obtained by recombining the limiting difference and sum noises. Set $P(0)=0$ and
\[
 P(v)=\int_{\log(c/v)}^\infty \sqrt{ce^{-s}}\sigma(ce^{-s})\,dW_R(s),
 \qquad 0<v\le c .
\]
We justify convergence of these sums and integrals below. For comparison, their finite initial paths on the right, with linear interpolation, are
\[
 P_M(v)=M^{-1/2}\sum_{i\le \min(m,Mv)}V_i,\qquad 0\le v\le c .
\]
For each partition start two independent centered Gaussian paths at zero at $c$, with independent increments of variance density $\sigma^2$ on $[c,b]$. Before imposing sizes these pairs are independent of one another and of all preceding variables. Condition their endpoint sum to equal
\[
 z=-4bu-P^X(c)-P^Y(c)
\]
and multiply the measure by the density of this sum at $z$, once per partition. Denote the resulting finite measure by $\mu_D$. For each array let $Q$ agree with $P$ up to $c$ and continue it by the corresponding conditioned increments. The right tests are
\begin{equation}\label{e:II8}
 H(v)=2v(u^+-u^-)+\int_0^b \min(1,v/x)\,d(Q^+-Q^-)(x),\qquad 0<v\le b .
\end{equation}
The integral is defined by parts, with weight one at zero.

\begin{proposition}[Endpoint limits]\label{joint}
For each fixed $D$,
\[
 \nu_D(B)\longrightarrow
 \mu_D\{L_k\ge0\ \text{for all }k\ge1,\ H(v)\ge0\ \text{for all }0<v\le b
             \ \text{in every pair}\}.
\]
Without reference conditioning the size probability for one partition is asymptotic to $C_*/S$ with $0<C_*<\infty$.
\end{proposition}
\begin{proof}
First work under $A(D)$ before imposing sizes. For fixed $k$ the normalized comparison converges to $L_k$. On any finite set of blocks this follows from Lemmas~\ref{reference} and~\ref{local} and the measurable approximation following them, since the rounding vanishes there. For $L\gg k$ the tail on each dyadic block has first moment $O(\sqrt{k/L})$ by \eqref{e:II5} and the original variance bound. These bounds are summable and pass to the limit.

Each $L_k$ has no atom at zero. Cut at a dyadic block boundary past log time two and condition on all suffix noises and suffix auxiliary variables. By Theorem~\ref{ends}(6) the prefix law is absolutely continuous relative to ordinary noise. Equivalently, one can first condition beyond a longer integer prefix and then disintegrate over the intervening noise. With the independent prefix uniforms, ordinary noise gives a product density for the prefix exponentials. Their nontrivial linear combination thus has no atom, even after adding the fixed suffix contribution.

The paths $P_M$ converge jointly to the continuous paths $P$. The bound \eqref{e:II6} makes the uniform error in replacing the sums by the corresponding integrals against $\sigma(x/M)dW(x)/\sqrt M$ tend to zero in mean by geometric summation. The interval below $\delta M$ costs $O(\sqrt\delta)$ in maximal first moment by \eqref{e:II5}. On the remaining compact piece the change of coordinates $s=\log((m+1)/x)$ gives weight $\sqrt{c e^{-s}}\sigma(c e^{-s})$ in the limit, integrated from $\log(c/v)$ up to $\log(c/\delta)$. Integration by parts gives continuity in the noise primitives, with the cell endpoints shifted by at most $1/M$ in $v$. The same summable bounds on dyadic blocks give the continuous extension to zero. These limits are independent of the left limits and the sides.

We next impose the exact sizes. Before conditioning, the final paths of partial sums of $V_i/\sqrt M$ converge to these Gaussian paths by the functional CLT, rescaling the domain linearly to $[c,b]$. Keep the positive array free and apply the lattice local CLT and bridge convergence of Lemma~\ref{bridge} to the negative array at the residual target. This target is always on the correct shifted lattice by integrality of $n$. After multiplication by $S$ probabilities are uniformly bounded and converge to the Gaussian endpoint density whenever the standardized target converges. Thus convergence holds jointly, for example by representing the preceding convergent variables with almost sure convergence and applying bounded convergence to bounded continuous tests. The same argument without reference conditioning, using the ordinary functional CLT on initial arrays, gives $\Pr(\text{size }n)\sim C_* / S$ with $0<C_*<\infty$.

For $k/M\to v$ in a compact subinterval of $(0,b]$, $k\le d_{\min}$, the comparisons divided by $S$ converge as processes to $H(v)$ in \eqref{e:II8}.

Indeed the per-index deterministic contribution from changing the side is asymptotic to $2k$ near $bM$ (including the square term), the graphical subtraction is negligible, and summation by parts gives continuity in the paths uniformly on these intervals. The weights have bounded variation and the linear change of domain tends uniformly to the identity.

The $O(\sqrt M)$ extra comparisons between sides for bounded $u$ change the scaled tests by $o(1)$ in measure. Each row or column there has length $bM+o(M)$ uniformly. For the upper bound use the length at $d_{\min}$ and the terminal $O(\sqrt M)$ geometric entries as in the exponent proof. For the lower bound on the smaller side there are with probability tending to one at least $d_{\max}-d_{\min}$ extra rows and columns of length at least $(b-\epsilon)M$ for each fixed small $\epsilon>0$. Indeed the corresponding terminal interval of indices has unweighted sum of mean of order $\epsilon M$ and fluctuations $O(\sqrt M)$ in second norm by the reserved-array estimate. Now let $\epsilon$ decrease and use tightness of the sides.

On any such compact interval the joint minimum in \eqref{e:II8} has no atom at zero. Conditional on the sum of the two final paths in each partition, their differences are still free Gaussian paths. A common direction adding positive multiples of $\sigma^2(x)\,dx$ to positive increments and subtracting the same from negative ones increases every test uniformly there. Conditioning on the remaining Gaussian coordinates proves the assertion. Thus both compact ends have convergent test masses and by Lemma~\ref{interior} so does $\nu_D(B)$.
\end{proof}

\enlargethispage{-\baselineskip}
\section{Removing the reference condition}

\begin{proposition}\label{remove}
Let $\nu$ be the law of the arrays and sides without Gaussian conditioning, restricted to $|u|\le\log M$ for each side and to the $a$ exact size events, then multiplied by $S^a$. Then $\nu(B)/Z$ tends to a strictly positive finite constant. In the one-partition problem this constant is unchanged if the graphical margin $k$ is omitted.
\end{proposition}
\begin{proof} By Proposition~\ref{joint} and \eqref{e:II3}, $\nu(B\cap A(D))/Z$ converges for each fixed $D$. For integer $j\ge1$,
\[
  \nu(B\cap(A(j+1)\setminus A(j)))/Z\le C_p (2+j)^C j^{-p}.
\]
Indeed under $A(j+1)$ there must be a discrepancy at least $j e^{-\eta(l+1)}$ on some unit interval, so use \eqref{e:II7}, sum over intervals, and apply \eqref{e:II4}. This is summable for large fixed $p$. As the events exhaust the space, $\nu(B)/Z$ has a finite limit, unchanged on omitting the $k$ subtraction in the graphical case since every fixed-$D$ limit is unchanged.

To see strict positivity, first use only low arrays through $m$, with no size constraint. For each pair require
\[
             \sum_{i\le m} w_k(i)(V_i^+-V_i^-)\ge0
                     \quad(1\le k\le m).
\]
Call the joint event $B_0$. Its probability is $\gg Z$. Indeed under $A(0)$ the middle tests on $J\le\log k\le T-J$ pass with probability at least $1/2$ for fixed sufficiently large $J$ by Lemma~\ref{couple} and the margin bound in Lemma~\ref{reference}. Each remaining dyadic interval of tests has unconditioned probability bounded below by the block argument of Section~I.3, which uses only variance and moment bounds valid up to $cM$. Apply Harris's inequality to the middle and these boundedly many end events, all increasing in the independent differences.

The same summable estimate applies to $\Pr(B_0\setminus A(D))/Z$ by summing the shells from $D$ onwards, now using Lemma~\ref{couple} without the final arrays. Thus for large fixed $D$ we retain probability $\gg Z$ inside $A(D)$. Under $A(D)$ the individual initial endpoints $P_M(c)$ are tight by the path convergence in the proof of Proposition~\ref{joint}. By \eqref{e:II4}, imposing a large fixed bound on these endpoints still retains probability $\gg Z$. Restrict independently to $|u|\le1$ for each side. The final-block construction of Section~I.4 now supplies all required margins and exact sizes at conditional cost $\gg S^{-a}$. Indeed $B_0$ supplies the nonnegative initial comparisons. Their values remain constant for $k\ge m$ since $w_k(i)=1$ for $i\le m$. The bounds just imposed on $P_M(c)$ control the normalized initial totals. This proves positivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let $L_a$ denote the limit in Proposition~\ref{remove} for $a$ comparisons, and $C_{0,a}$ the corresponding constant in \eqref{e:II3}. Write $q_M$ for the unconditioned probability of size $n$. The omitted side tails are smaller than every inverse power of $M$, even after size conditioning. For even $n$ we obtain
\[
 p(n)\sim\frac{\nu(B)}{S q_M}
 \sim\frac{L_1 C_{0,1}}{C_*}e^{-\theta T}.
\]
Omitting the margin gives the same equivalent along all integers. For two independent partitions the probability of one specified direction is
\[
 \Pr(\lambda\unrhd\mu)\sim\frac{\nu(B)}{(S q_M)^2}
 \sim\frac{L_2 C_{0,2}}{C_*^2}e^{-2\theta T}.
\]
The two directions intersect only at equality, whose probability is the reciprocal of the number of partitions, exponentially small in $\sqrt n$ by Hardy and Ramanujan~\cite{HR}. Thus the second equivalent is doubled for $r(n)$. Since $T=\log M+\log c+o(1)$ and $M$ is a fixed positive multiple of $\sqrt n$, these are the asserted powers with positive constants.
\end{proof}

\Needspace{10\baselineskip}
\section*{Part III. Conditioning at the ends of a Gaussian moving average}
\setcounter{section}{0}
\renewcommand{\theHsection}{III.\arabic{section}}
\renewcommand{\thesection}{III.\arabic{section}}

We now prove Theorem~\ref{ends}. We write $\omega$ for the exponential decay rate of the kernel and $\theta_g$ for its persistence exponent. We first control what conditioning can cost on one unit interval, then use resampling to identify the limiting laws. Finally we compare the costs of surviving on one long interval and on two adjacent intervals.

\section{Uniform bounds}

We condition above any continuous nonpositive barrier $h$. On each interval of length at most one the probability of exceeding 1 is bounded below uniformly. A unit-length piece of noise within distance two gives a scalar Gaussian direction with coefficients bounded below on this interval. The residual supremum has bounded mean by the variance and derivative bounds. This also excludes atoms for the minimum relative to a continuous barrier. Gaussian association applies because every pair of outputs has nonnegative covariance.

For a fixed set of test times in $[0,T]$, write $A(h)$ for survival at those times above $h$, $A=A(h)$ and $\Pr_A$ for the conditional law. For $f$ extended by zero off $[0,T]$, put $N(f)=\sum_j\|f\|_{L^2[j,j+1]}$.

\begin{lemma}[Local cost of conditioning]\label{cost}
The following estimates are uniform in the test times, $T\ge2$ and the continuous nonpositive barrier $h$.
\begin{enumerate}
\item On a specified unit interval, the conditional probability of a margin at most $\epsilon$ at some test time is at most $C\epsilon$ for $0<\epsilon\le1$.
\item For another continuous nonpositive barrier $\tilde h$,
\[
 |\log\Pr(A(h))-\log\Pr(A(\tilde h))|
 \le C\sum_j\sup_{[j,j+1]\cap[0,T]}|h-\tilde h|
\]
where the sum uses blocks meeting $[0,T]$. In particular,
\begin{equation}\label{e:III2}
 1\le\Pr(A_T(D))/Z_T\le e^{C_\eta D}.
\end{equation}
\item For all $p\ge2$ and deterministic $f\in L^2[0,T]$,
\begin{equation}\label{e:III3}
 \|W(f)\|_{L^p(\Pr_A)}\le C\sqrt p N(f).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
We first prove the estimate for a single block of noise. Let $D_T$ be the supremum of $\log\mathbf E_A e^{W(f)}$ over tests $f$ supported in one such block with norm at most one, and events $A$ testing the barrier on an arbitrary subset of times (finite sets suffice). The subscript denotes conditioning. For this auxiliary supremum we allow all thresholds up to one. This supremum is finite for fixed $T$, by association and a uniform positive probability for exceeding 1 on each block. By Hölder, for $N(q)\le1$,

\begin{equation}\label{e:III1}
                     \log\mathbf E_A e^{W(q)}\le N(q)D_T.
\end{equation}

To bound the moment for $\lambda f$, translate the noise by $\lambda f$ and discard tests within distance $l\ge1$ of its block. If $A'$ denotes the remaining unshifted event, $\Pr(A')/\Pr(A)\le e^{C(1+l)}$ by association. On the remaining times the upward shift is at most $C|\lambda|e^{-\omega\,\mathrm{dist}}$ where distance is to that block. It is dominated by the shift produced by a nonnegative $q$ of $N(q)\le C'|\lambda| e^{-\omega l}$. Indeed on each remaining unit interval use a constant on a unit piece of noise within distance two to dominate its supremum, using the strictly positive minimum of $g$ on $[-2,2]$, and sum the resulting geometric series. Taking $l=C_0+\omega^{-1}\log(1+|\lambda|)$ makes $N(q)\le1/2$. Consequently
\[
 \log\mathbf E_A e^{\lambda W(f)}
 \le \lambda^2/2+C(1+l)+\log\mathbf E_{A'}e^{W(q)}
 \le \lambda^2/2+C(1+l)+D_T/2 .
\]
Here the Cameron–Martin formula for the $q$ translation also has a term $-\|q\|_2^2/2$ which we dropped. At $\lambda=1$ this bounds $D_T$ by an absolute constant for the given kernel. For arbitrary $\lambda$ we obtain Gaussian tail bounds by Chernoff.

In particular the conditional first moment of $|W(f)|$ is at most $C N(f)$ for general $f$ by splitting it across blocks. Raising thresholds on a unit interval by $\epsilon\le1$ from a nonpositive barrier costs at most $C\epsilon$ in log probability. Indeed a positive local translation $q$ of $N(q)\le C\epsilon$ carries the original event into the raised event. The probability ratio is at least $\mathbf E_A \exp(-W(q)-\|q\|_2^2/2)\ge e^{-C'\epsilon}$ by Jensen. Thus the conditional probability of coming within $\epsilon$ of the barrier anywhere on that block is $O(\epsilon)$. Subdividing changes into steps of at most one shows that changing between any two nonpositive barriers costs in log probability at most $C$ times the sum over unit blocks of the supremum of the absolute changes. Pass from finite tests to continuous monitoring by dense grids. Summing the geometric envelope gives \eqref{e:III2}.

The single-block Gaussian tail estimate gives \eqref{e:III3} for functions supported on one block. The general estimate follows by Minkowski's inequality.

This extends to independent extra noise or a bounded product of conditioned systems with constants adjusted. Grids of unit blocks may be translated or reflected at bounded cost.
\end{proof}

Items (1) and (2) of Lemma~\ref{cost} prove parts (4) and (5) of Theorem~\ref{ends}, respectively.

By the increment moment bounds in item (3), the primitives are tight on compact sets, and fixed $L^2$ tests of bounded support follow by approximation. For a differentiable family of kernels $f_t$ on a compact unit time block, all conditional $L^p$ norms of the supremum of $|W(f_t)|$ are bounded by
\begin{equation}\label{e:III4}
        C\sqrt p\left(N(f_{t_0})+\int N(\partial_t f_t)\,dt\right),\quad p\ge2,
\end{equation}
by the fundamental theorem of calculus and Minkowski. This gives Gaussian tails at the indicated scale. For moving averages, truncating noise beyond distance $l$ from a fixed block incurs $O(e^{-\omega l})$ in this bound. Hence in any endpoint limit the convolutions converge locally jointly with the noise, and the margin bounds pass to the limit by open sets.

\section{Resampling and uniqueness}

\begin{lemma}[Conditional prefix law]\label{resample}
Take a joint subsequential limit of the two ends. On the left write $Y(t)$ for the convolution of the half-line noise, $h(t)=-D e^{-\eta t}$ for its barrier. For any integer $k\ge2$ write $Y=L+R$ using the noise on $[0,k]$ and $(k,\infty)$ respectively. Given the right portion $(k,\infty)$ of this half-line and also the entire opposite end, the law of the prefix is ordinary white noise $\gamma_k$ conditioned to lie in $S(R)=\{x:L_x+R\ge h\text{ on }[0,\infty)\}$, where $L_x$ denotes the prefix contribution. Thus, writing $\mathcal F$ for the observed noise,
\begin{equation}\label{e:III5}
  \Pr(\text{prefix}\in dx\mid\mathcal F)=\frac{\mathbf1_{S(R)}(x)\,\gamma_k(dx)}{\gamma_k(S(R))}.
\end{equation}
This holds also with the opposite end unobserved, and with left and right interchanged and $g$ reflected.
\end{lemma}
\begin{proof}

At finite $T$, given the noise beyond $k$, draw a second prefix independently from ordinary white noise. Accept it if the new path also survives throughout. The joint measure of the original and proposed noise on acceptance is symmetric under interchanging their prefixes. This identity passes to the limit. On $[0,J]$ the candidate minimum relative to the barrier has no atom at zero by a positive direction of the fresh prefix. On unit intervals starting at $j>J>k$ the change has expected supremum $O(e^{-\omega (j-k)})$ by \eqref{e:III4}. A rejection there costs $O(e^{-\omega (j-k)/2})$ by the margin bound and Markov's inequality, both in the limit and before taking it. This proves the symmetry for bounded continuous local tests and hence as measures. On disintegrating with respect to the unchanged noise the identity is
\[
                 \xi(dx)\mathbf1_{S(R)}(y)\gamma_k(dy)
                 =\xi(dy)\mathbf1_{S(R)}(x)\gamma_k(dx).
\]
Here $\xi$ is the conditional prefix law and is supported on $S(R)$. Almost surely $\gamma_k(S(R))>0$. Indeed beyond some random finite point $R(t)-h(t)\ge e^{-\omega (t-k)/2}$ by the summable margin estimates and \eqref{e:III4} for the original prefix. A fresh prefix exceeds the negative of that envelope throughout a sufficiently far tail with probability at least $3/4$ by \eqref{e:III4}. On the remaining compact interval its absolute supremum is bounded with probability at least $3/4$ for a sufficiently large bound. Add a large positive deterministic constant to that prefix noise, which translates its law to an equivalent law and increases the path everywhere, uniformly on the compact interval. This proves positivity and \eqref{e:III5}.
\end{proof}

\begin{proof}[Proof of parts (1), (2) and (6) of Theorem~\ref{ends}]
We seek a lower bound, uniform in $k$, on the common part of the prefix laws for typical suffixes. Such an overlap will prevent different tail events from inducing mutually singular laws on long prefixes. For every $\epsilon>0$ the suffix has probability at least $1-\epsilon$ of satisfying, for fixed large $D_{*},J$ independent of $k$,
\[
 \begin{aligned}
 |R(t)|&\le D_{*} e^{-\omega (k-t)/2} &&(0\le t\le k),\\
 R(t)-h(t)&\ge-D_{*} &&(k\le t\le k+J),\\
 R(t)-h(t)&\ge e^{-\omega (t-k)/2} &&(t\ge k+J).
 \end{aligned}
\]
This follows by \eqref{e:III4} and the preceding tail argument, choosing $J$ first. For such suffixes, $\gamma_k(S(R))$ is at most $C_{D_*}$ times $p_k=\gamma_k\{L\ge h\text{ on }[0,k]\}$ by the barrier comparison in Lemma~\ref{cost}(2) with the barrier lowered by the first envelope.

There is a common subset of every one of these admissible prefix sets of $\gamma_k$-mass at least $c_{D_*,J}p_k$. Start by imposing $L\ge h$ up to $k$. Under this law \eqref{e:III4} still applies beyond $k$, so with probability at least $3/4$ we have $L(t)\ge-e^{-\omega (t-k)/2}$ for $t\ge k+J$ (increase $J$ in advance if necessary), and with probability at least $3/4$ we have $L$ bounded below by a uniform constant on $[k,k+J]$. Translate the prefix by
\[
                         f(s)=C_{D_*,J}'e^{-\omega (k-s)/2}.
\]
By strict positivity of $g$ on compact intervals this adds at least the first envelope on $[0,k]$ and enough on $[k,k+J]$ to meet all the tests. Both $N(f)$ and $\|f\|_2$ are bounded independently of $k$. Restrict further to $|W(f)|$ bounded with conditional probability at least $3/4$ by \eqref{e:III3}. The Gaussian translation formula on this subset gives the claimed lower bound. Thus all these conditional prefix laws dominate a single probability measure times a positive constant independent of $k$.

Any mixture of two possible left limits satisfies \eqref{e:III5} with the same conditional kernel, and the same bounds. Its tail sigma field is trivial. Indeed if a tail event and its complement both have positive probability, choose $\epsilon$ less than half the smaller probability. Conditional on either event the prefix law then still contains at least half the common component just obtained, at every $k$. This precludes separation in total variation, whereas approximating the event by prefix events via martingale convergence gives separation tending to one. The argument works for the intersection of the completed suffix sigma fields.

The density of either left limit relative to their equal mixture is measurable with respect to each completed suffix field by \eqref{e:III5}, hence constant. This gives uniqueness. Likewise conditioning the left limit on any event of positive probability at the opposite end preserves \eqref{e:III5}, so its density relative to the original left limit is constant. Thus the limits are independent.

For part (6), the limiting noise on any fixed finite prefix is absolutely continuous relative to ordinary noise by \eqref{e:III5}. Furthermore, for a compact interval of times the minimum of the limiting convolution relative to any continuous threshold has no atoms. Indeed given the suffix, ordinary prefix noise has a direction positive throughout that time interval. The same applies to a finite product of independent ends for any Gaussian test family with a well-defined continuous suffix contribution under the limiting laws and with a common strictly positive direction in a finite prefix, by conditioning on the suffixes.

Finally under $A_T(D)$, testing the zero barrier at distance at least $J$ from both ends costs at most $O_D(e^{-\eta J})$ in failure probability by Lemma~\ref{cost}(1). On the two remaining compact intervals the test probability converges by endpoint convergence and absence of boundary atoms. Thus $\Pr(A_T(0)\mid A_T(D))$ converges, and \eqref{e:III2} bounds the limit away from zero.
\end{proof}

\section{Comparing events with the same interior}

\begin{proposition}[Comparison criterion]\label{criterion}
Take a fixed finite collection of independent systems as above, all of length $T$ with possibly different kernels, and allow additional independent noise. Let $A(D)$ be the intersection of their $A_T(D)$ and $Z=\Pr(A(0))$. Consider an event $B$ of nonnegativity of continuous centered Gaussian linear tests of these noises. The following conditions suffice for $\Pr(B)/Z$ to converge to a finite strictly positive limit.

\begin{itemize}
\item There is one output per system on $[0,T]$, with optional additional compact tests at the ends. On each unit block at distance $l$ from the nearer endpoint, the $L^p$ norm of the supremum of the absolute difference between the output and the corresponding $X_T$ is at most $C\sqrt p\,e^{-\beta l}$ for $p\ge2$ and some $\beta>\eta$. This is required uniformly under conditioning on $A(D)$ for every $D\ge0$.
\item Under $A(D)$ the target outputs on every fixed length from the ends, including the additional tests, converge jointly as continuous functions for each fixed $D$. The limit of each such compact minimum has no atom at zero.
\item For every fixed length $J$ there is a deterministic Gaussian translation of bounded $N$ (uniformly in $T$, allowed to depend on $J$) which increases all reference and target outputs weakly and the target outputs on those compact end pieces by at least one, including the additional tests.
\end{itemize}
\end{proposition}
\begin{proof}

Under $A(D)$ the requirements of $B$ at distance at least $J$ fail with probability tending to zero uniformly in $T$ as $J\to\infty$ for fixed $D$. Sum the margin bound at scale $D e^{-\eta l}+e^{-\beta l/2}$ and apply the first hypothesis with $p=2$ and Markov’s inequality to the differences. Thus $\Pr(B\mid A(D))$ converges. For $D=0$ it has positive lower limit. Choose $J$ so the middle tests hold with conditional probability at least $3/4$. The end outputs are bounded below by a fixed constant with probability at least $3/4$ by tightness. A fixed multiple of the translation enforces all the tests while retaining $A(0)$, at bounded relative cost by Jensen’s inequality and \eqref{e:III3}.

It remains to pass from the intersection to $B$ alone. For integer $m\ge1$,
\[
 \frac{\Pr(B\cap(A(m+1)\setminus A(m)))}{Z}
       \le C e^{C(m+1)}\sum_{l\ge0}\exp(-c_1m^2 e^{2(\beta-\eta)l}).
\]
To obtain this estimate use \eqref{e:III2}, then under $A(m+1)$ failure of $A(m)$ on $B$ requires a discrepancy at least $m e^{-\eta(l+1)}$ on some block. The bound is summable in $m$. The events $A(m)$ exhaust the space for each finite $T$, and each intersection ratio has a limit by Theorem~\ref{ends}(2), proved above, and the compact comparison. This proves the assertion.
\end{proof}

\section{Joining intervals}

\begin{proof}[Proof of part (3) of Theorem~\ref{ends}]
First apply Proposition~\ref{criterion} with one system and target the stationary process, adding independent white noise outside $[0,T]$. The missing tails satisfy \eqref{e:III4} with exponential decay, and the end limits are the half-line laws completed with independent outside noise, by truncation. For the second application use two adjacent intervals of length $T$ with independent reference systems and target the single convolution on their union. On either interval the difference comes from the other interval and again decays exponentially with distance from the join. The compact limits use the two independent inner ends at the join and the two independent outer ends at the extremes. In both applications compact minima are atomless by the conditional absolute continuity in Lemma~\ref{resample}, and positive translations on unit pieces just inside the ends meet the third condition by strict positivity of $g$.

Thus $\Pr(\min X\ge0\text{ on }[0,T])/Z_T$ and $Z_{2T}/Z_T^2$ have positive finite limits. In particular $f(T)=\log Z_T+\theta_g T=o(T)$ and $f(2T)-2f(T)\to \ell$ for a finite constant $\ell$. Iterating the identity and using $2^{-j}f(2^j T)\to0$ gives
\[
 f(T)=-\sum_{j\ge0}2^{-j-1}(f(2^{j+1}T)-2f(2^jT))\longrightarrow-\ell .
\]
\end{proof}

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean result \texttt{partition\_equivalents} covers the
probabilities in Theorem~\ref{th:main} and the limiting ratios, with implicit
positive constants. It concerns uniform laws on integer partitions
and actual graph realizability. Lean proves $0<\theta\le1/2$. The sharper bounds in Corollary~\ref{cor:rates} and the general moving-average theorem are outside this verification.
The \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R007-SCOPE.md}{formalization notes}
and the \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/enumerative-combinatorics/r007-graphical-partitions-and-dominance/equivalent.md}{archived proof of the equivalents}~\cite{Archive}
give the precise scope and sources of the Lean proof.

To accommodate Hexagon's file-count limit, the sources of the
1,158 project modules are stored
as JSON data in \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs. On four cores the full replay took
55 minutes in the January 2027 checks.

The file \path{anc/chronology.json} contains the earlier texts
and the GitHub record of the push of 12~December 2026
(commit \texttt{31502eb23d}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the partition equivalents in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par

\end{document}